\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[letterpaper,textwidth=6.13in,textheight=9in,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Regular spherical designs on the two-sphere for consecutive cardinalities},
  pdfauthor={Haohai Li}}
\newtheorem*{theorem}{Theorem}
\newtheorem*{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{Regular spherical designs on the two-sphere\\[3pt]for consecutive cardinalities}
\author{Haohai Li}
\date{}
\makeatletter
\renewcommand{\maketitle}{\begin{center}
  {\LARGE\bfseries \@title\par}\vspace{9pt}
  {\large \@author\par}
\end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We prove that for strengths $6,7,8,9$ there are regular spherical designs
on $S^2$ of every size starting at $28,36,44,54$, respectively.
We also obtain 26 points at strength 6 and 34 at strength 7.
A full-rank solution allows us to separate coincident nodes, so we can
add sizes without arranging disjoint configurations first.
We supply a Lean proof with 82 integer certificate checks.
\end{abstract}

\section{The result}
A spherical $t$-design is a set of distinct points $x_1,\ldots,x_N$ on
the unit sphere in $\R^3$ such that
\[
  \frac1N\sum_{i=1}^N f(x_i)=\int_{S^2} f\,d\sigma
  \qquad(\deg f\le t),
\]
where $\sigma$ is surface area divided by $4\pi$. We call a design
\emph{regular} if, as the points move on the sphere, the differential
of the moment map is onto. We use one coordinate for each member of a
basis of polynomials of degree at most $t$ restricted to $S^2$, modulo constants.

\begin{theorem}
For each strength in the table there is a regular design of every size
in the middle column. Near such a design the ordered solutions form a
real analytic manifold of dimension $2N-t(t+2)$. The tangent space
modulo infinitesimal rotations has dimension $2N-t(t+2)-3$.
\end{theorem}
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Strength $t$ & Sizes $N$ proved here & Sizes checked directly\\
\midrule
6 & $26$ and all $N\ge 28$ & $26$, $28$--$35$\\
7 & $34$ and all $N\ge 36$ & $34$, $36$--$43$\\
8 & All $N\ge 44$ & $44$--$53$\\
9 & All $N\ge 54$ & $54$--$107$\\
\bottomrule
\end{tabular}
\end{center}

Hardin and Sloane \cite[abstract and Table I]{HS} predicted all these
sizes. Their table distinguishes proofs from numerical candidates.
For instance, the 29-point 6-design and 37-point 7-design both carry
the numerical label V3. Here the local dimensions after removing
rotations are 7 and 8, respectively. Earlier proofs already cover some sizes. For example,
the public certificates in \cite{DZ} include $(N,t)=(26,6)$ and
$(42,8)$. We make no claim of minimality or priority for individual cases.

The general theorem of Bondarenko, Radchenko and Viazovska
\cite[Theorem 1]{BRV} gives existence for $N\ge C_2t^2$.
Our aim is to give explicit consecutive ranges for small $t$ and
certify full rank throughout. This has a practical consequence.
Any sufficiently small change of the equal weights preserving their
sum can be accommodated by moving the nodes. Indeed the moment
equations with weights as parameters still have surjective node
differential at the original solution, so the implicit function theorem
applies.
\newpage
\section{Why regularity suffices}

For $p=(a,b,c)$ write $m_p(X,Y,Z)=X^aY^bZ^c$ and $d=a+b+c$.
Use the monomials with $1\le d\le t$ and $c\le1$. They span modulo
constants since $Z^2=1-X^2-Y^2$. They are independent modulo constants
because $A(X,Y)+ZB(X,Y)$ vanishing at both signs of $Z$ over the open
disk forces $A=B=0$. There are $\binom{t+2}{2}+\binom{t+1}{2}-1=t(t+2)$
such monomials. The constant integrates exactly for every nonempty list.
The means $\mu_p$ vanish for any odd exponent and
otherwise equal
\[
 \mu_p=\frac{(a-1)!!(b-1)!!(c-1)!!}{(d+1)!!},\qquad (-1)!!=1.
\]
Indeed, a standard Gaussian in $\R^3$ has independent radius and uniform
direction. Integration by parts gives the numerator for its coordinate
moment and the denominator for its radial moment of order $d$.

For a list of $N$ triples, allowing repetitions, define $F=F_{N,t}$
by its $m=N+t(t+2)$ rows
\[
 F_i(x)=|x_i|^2-1,\qquad
 F_p(x)=\sum_{i=1}^N\bigl(m_p(x_i)-\mu_p\bigr).
\]
A zero with distinct nodes is a design, and conversely, by the basis
calculation above. At a zero the length differentials are independent, and their common
kernel consists of the tangent velocities. Thus $DF$ is onto exactly
when the moment differential on these velocities is onto. Call such a
zero regular.

\begin{lemma}
Every regular zero can be approximated by regular zeros with distinct
nodes. At fixed strength the sizes of regular designs are closed under
addition.
\end{lemma}

\begin{proof}
By the analytic implicit function theorem, near a regular zero $x$ the zero set is an analytic manifold with
tangent space $K=\ker DF(x)$, and surjectivity persists.
For any collision $x_i=x_j=z$, pick a nonzero $v\perp z$.
The velocity supported at $i,j$ with entries $v,-v$ lies in $K$.
The length derivatives vanish separately and the two contributions
to every moment derivative cancel.

Consequently $w_i=w_j$ defines a proper subspace of $K$ for each
collision. Pick $w$ outside their finite union, which is possible over $\R$. A curve of zeros
through $x$ with velocity $w$ separates every colliding pair for
all sufficiently small nonzero times. The other pairs stay distinct.

Finally, concatenate two regular designs. To prescribe the derivative
output, assign each component its required length variations and
assign all moment variations to the first component, zero to the
second. This proves surjectivity even for overlapping lists. Apply
the first assertion.
\end{proof}

Given the direct checks in the table, we obtain every $N\ge54$ at
strength 9 by writing $N=54q+s$ with $q\ge0$ and $54\le s\le107$ and applying the lemma.
Dropping moment rows preserves surjectivity. Descending through the
table, we need only fill the remaining intervals and the two isolated sizes.
\par The local dimension is $3N-m$. Rotations preserve the equations
at zeros, and degree-two exactness gives $\sum_i x_ix_i^\top=NI_3/3$.
Thus the nodes span $\R^3$, so $u\mapsto(u\times x_i)_i$ is injective
and contributes exactly three dimensions.
\newpage
\section{The finite verification}
Chen and Womersley \cite{CW} studied verification for underdetermined
systems. Chen, Frommer and Lang \cite[pp.~291, 304]{CFL} certified
fundamental designs with $(t+1)^2$ points for $1\le t\le100$.
These designs are regular. A dependence among moment differentials would give a
nonconstant restricted polynomial with all rotation derivatives
vanishing at the nodes. These derivatives have degree at most $t$,
so fundamentality (injectivity of evaluation) makes them vanish everywhere,
a contradiction. This injectivity fails when $N<(t+1)^2$.  

\paragraph{Certificate.}
Damped least-squares iterations from spiral seeds gave the centers.
We rounded each center and a Jacobian pseudoinverse to obtain rational
$P$ and $R$.
With maximum norms and induced matrix norms, $r=10^{-13}$ and $J=DF$,
all 82 certificates satisfy
\[
 \norm{P}\le1.001,\quad \norm{F(P)}\le r/2,\quad
 \norm{R}\le6000,\quad
 \max_{i,j}|(I-J(P)R)_{ij}|\le1/3000.
\]
Since $m\le300$, summing along each row gives $\norm{I-J(P)R}\le1/10$.
On $\norm{x-P}\le6000r$ the coordinates are bounded by $1.002$.
Counting ordered pairs of factors in a degree-$d$ monomial bounds the
sum of absolute second partials by $d(d-1)1.002^{d-2}$ for $d\ge2$.
As $N\le107$ and $t\le9$, a Lipschitz constant for $J$ is
$10^5$, also covering the length rows.

On the closed $r$-ball about zero in $\R^m$ put $T(u)=u-F(P+Ru)$.
Then
\[
 \norm{DT(u)}\le 1/10+10^5\cdot6000^2 r=0.46<1/2.
\]
Since $\norm{T(0)}\le r/2$, this is a contraction into the ball.
At its fixed point, $x=P+Ru$ is a zero and $J(x)R=I-DT(u)$ is
invertible. This proves regularity and completes the proof.

\paragraph{Reproduction.}
In \texttt{anc/}, run \texttt{python verify.py} to check the bounds using
the stored integers $10^{15}P$ and $10^{10}R$. To rebuild the Lean proof
from these data, run \mbox{\texttt{lake exe cache get}} followed
by \mbox{\texttt{lake env python -B replay.py}}.
The main theorem in \texttt{Spherical.lean} uses the normalized area
integral in spherical coordinates and separates colliding pairs
successively. The 82 integer evaluations use \texttt{native\_decide} and
trust the Lean 4.29.0 compiler. The observation on varying weights
is outside the formalization.

\paragraph{AI assistance.}
OpenAI Codex helped develop the proof, wrote the Lean formalization,
checked the computations, reviewed the literature and drafted this note.

\end{document}